\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Cutoff loss and finite-cluster radius in supercritical long-range percolation},
  pdfauthor={Yan Ru Pei},
  pdfkeywords={long-range percolation, truncation, finite susceptibility, truncated one-arm probability, transitive graphs}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\fin}{\mathrm f}
\title{Cutoff loss and finite-cluster radius in\\supercritical long-range percolation}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 14, 2026\\[4pt]\small\href{https://doi.org/10.5281/zenodo.25218494}{https://doi.org/10.5281/zenodo.25218494}}
\begin{document}
\maketitle

\begin{abstract}
Consider supercritical bond percolation at intensity $\beta$ on a transitive graph of superlinear growth. The symmetric invariant rates are summable and have connected support of unbounded range. Let $T(R)$ be the total rate per vertex of bonds longer than $R$, $\theta$ the percolation probability and $\chi_{\fin}$ the expected cluster size with infinite clusters counted as zero. Deleting these bonds lowers the percolation probability by $\beta\theta\chi_{\fin}T(R)+o(T(R))$. The probability that the root cluster is finite and contains such a bond is $\beta(1-\theta)\chi_{\fin}T(R)+o(T(R))$. Both errors are $O(T(R)^2)$ for doubling tails. If $T$ is doubling and $T(R+1)/T(R)\to1$, the probability that the root cluster is finite and has radius greater than $R$ is asymptotic to $\beta(1-\theta)\chi_{\fin}T(R)$. We use M\"onch's finite-cluster bound to control the effect of deleting a finite set of vertices. The argument requires no mass-transport assumption. An example on $\mathbb Z^2$ shows that doubling alone allows the normalized radius probability to oscillate.
\end{abstract}

\section{The two outcomes of a long bond}

A finite cluster at cutoff $R$ may touch a bond longer than $R$ in the full model. Restoring all omitted bonds then either joins it to infinity or produces a finite cluster containing a long bond. We compute both probabilities to first order in the omitted rate. The factors distinguishing the two answers are the probabilities that a distant vertex belongs to an infinite or a finite component.

Let $H=(V,E)$ be an infinite, connected, locally finite graph with root $o$ and graph distance $d$. Let $J$ be a symmetric nonnegative kernel with zero diagonal, connected positive support and finite row sum $M=\sum_y J(o,y)$. A transitive subgroup of $\operatorname{Aut}(H)$ preserves $J$. We assume unbounded interaction range, so
\[
 T(r)=\sum_{y:\ d(o,y)>r}J(o,y)>0 \qquad (r\ge 0).
\]
Each unordered pair $\{x,y\}$ carries an independent Poisson number of bonds of mean $\beta J(x,y)$. Thus its opening probability is $1-e^{-\beta J(x,y)}$. At cutoff $R$ we keep exactly the bonds of length at most $R$. Write $C_R$ for the root cluster and $C=C_\infty$. Put
\[
 X_R=|C_R|\ind_{\{|C_R|<\infty\}},\qquad
 \theta_R=\Pp(|C_R|=\infty),\qquad
 \chi_{\fin}=\Ee X_\infty,\qquad \theta=\theta_\infty,
\]
where $X_R$ is zero on infinite clusters. Fix $\beta_c<\beta<\infty$, with $\beta_c$ the infimum of intensities for which $\theta>0$.

For a finite cluster $D$, write $L(D)$ for its longest open bond length, zero for a singleton. Write $\rad C=\sup_{x\in C} d(o,x)$. We compare
\[
 B_R=\{|C|<\infty,\ L(C)>R\},\qquad
 A_R=\{|C|<\infty,\ \rad C>R\}.
\]
Call $T$ doubling if $T(r/2)\le K T(r)$ for some $K<\infty$ and all large $r$. Call it long-tailed if $T(r+h)/T(r)\to1$ for every fixed real $h$ as $r\to\infty$. By monotonicity it suffices to check $h=1$.

\begin{theorem}\label{thm:main}
Suppose $H$ has superlinear growth, meaning that $\sup_{r\ge1}|B_H(o,r)|/r=\infty$, where $B_H(o,r)$ is a closed ball. Then as $R\to\infty$,
\begin{align}
 \theta-\theta_R &=\beta\theta\chi_{\fin}T(R)+o(T(R)),\label{eq:loss}\\
 \Pp(B_R)&=\beta(1-\theta)\chi_{\fin}T(R)+o(T(R)).\label{eq:long}
\end{align}
If $T$ is doubling, both remainders are $O(T(R)^2)$. If $T$ is also long-tailed, then
\begin{equation}\label{eq:arm}
 \Pp(A_R\mathbin{\triangle}B_R)=o(T(R)),\qquad
 \Pp(A_R)\sim\beta(1-\theta)\chi_{\fin}T(R).
\end{equation}
In particular, \eqref{eq:arm} holds whenever $T$ is regularly varying with index $-s$ for $s\ge0$.
\end{theorem}

Indeed, $T(ar)/T(r)\to a^{-s}$ for every $a>0$ implies doubling by taking $a=1/2$ and long-tailedness by squeezing between fixed dilations near one. The leading coefficients are positive since $\theta>0$ and isolation has probability $e^{-\beta M}$.

\paragraph{Related results.}
Moreno Alonso and Komj\'athy \cite[Lemma~1.1 and Theorem~1.2]{mak} obtained matching radius bounds for sufficiently large $\beta$ on graphs of polynomial growth of degree at least two with rates invariant under all automorphisms and comparable to a power of distance. M\"onch \cite[Corollaries~C.1 and C.2]{monch} proved two-sided bounds of order $T(R)$ for the cutoff loss under the hypotheses of Theorem~\ref{thm:main}, and for the radius probability under doubling and a mass-transport identity. His proof uses a single omitted bond for a lower bound and counts long bonds by Poisson deletion in \cite[(5.3)]{monch}. We use deletion from the root side and control the remaining graph after a finite set has been removed. This gives the coefficients and error bounds without a mass-transport identity.

A related coefficient arises in Demin's limit for diffuse interactions \cite[Theorem~13.2 and \S14.5]{demin}. In his transitive example with a fixed kernel positive on the base edges, added rates have fixed row sum $a>0$ and largest entry tending to zero. The limiting density $u$ satisfies
\[
 u=\theta+\Ee[1-e^{-\beta a u X_\infty}].
\]
At finite $\chi_{\fin}$, $0\le u-\theta\le\beta a\chi_{\fin}$, so dominated convergence gives $(u-\theta)/a\to\beta\theta\chi_{\fin}$ as $a\downarrow0$. In \eqref{eq:loss} the background kernel varies with the cutoff and the omitted mass vanishes in the same limit. Even a bounded number of displacements may carry most of that mass. For a continuum model with Pareto marks below the susceptibility threshold in the case $\delta<\tau$, Demin \cite[Theorem~14.1]{marked} obtained exact radius tails and a negligible symmetric difference with the longest-bond event. Here the remote endpoint must itself remain in a finite component, giving the factor $1-\theta$.

\paragraph{Input and quantitative form.}
The only input about supercritical clusters that we need is
\begin{equation}\label{eq:input}
 \Pp(n\le |C|<\infty)\le b e^{-c\sqrt n}\quad(n\ge1),
 \qquad \sup_{R\ge R_0}\Ee X_R^2<\infty
\end{equation}
for some $b,c>0$ and finite $R_0$. M\"onch's proof of Theorem~C \cite[(4.1) and \S5.1, p.~21]{monch} gives the displayed tail uniformly over all sufficiently large cutoffs including infinity, which implies both bounds. The hypotheses above match his model in \cite[\S1.1 and Theorem~A]{monch}. Only \eqref{eq:loss} uses the second bound. Thus one may replace the growth assumption throughout by \eqref{eq:input}, or just its first bound for \eqref{eq:long} and \eqref{eq:arm}.

Fix $q>0$ and set
\[
 U(r)=\sup_{m\ge1,\ m\in\mathbb N}m^{-q}T(r/m).
\]
Then $T(r)\le U(r)\to0$, by first discarding large $m$ using $T\le M$. Also $U(r/2)\le 2^qU(r)$. Under doubling one can increase $K$ to make the bound global, since $T$ is positive on every bounded interval. Iterating to the next power of two above $m$ gives $U(r)\le K T(r)$ for $q\ge\log_2 K$.

We will prove errors $O(T(R)U(R))$ in \eqref{eq:loss} and \eqref{eq:long}, and the estimate
\begin{equation}\label{eq:window}
 \Pp(A_R\mathbin{\triangle} B_R)
 \le C_q\big[T(R-h)-T(R+h)+U(R)U(h)\big],\qquad 0<h\le R/2.
\end{equation}
Constants may depend on the fixed model and $q$. For long-tailed doubling $T$, choose $q$ so that $U=O(T)$, divide by $T(R)$, let $R\to\infty$ with $h$ fixed and then let $h\to\infty$ to obtain \eqref{eq:arm}.

\section{Counting bonds after deleting vertices}

For a deterministic finite $F\subset V$, consider the full model induced on $V\setminus F$. Denote its law by $\Pp^F$ and its cluster at $z\notin F$ by $D$. Distances and diameters always refer to $H$, with $d(z,\varnothing)=\infty$. For a set $I$ of positive lengths put
\[
 t(I)=\sum_{y:\ d(o,y)\in I}J(o,y).
\]
For $j=0,1,2$ let $N_{I_1,\dots,I_j}(D)$ count ordered lists of $j$ distinct bond copies in $D$ with respective lengths in $I_1,\dots,I_j$. The empty list has count one. We write $\Ee^F[Y\,;\,D\text{ finite}]$ for integration on the event of finiteness.

\begin{lemma}\label{lem:marks}
For every integer $p\ge0$ and $j=0,1,2$ there are finite $a,k$ depending only on $p,j$ and the model such that
\begin{equation}\label{eq:marks}
 \Ee^F[|D|^p N_{I_1,\dots,I_j}(D)\,;\,D\text{ finite}]
 \le a(1+|F|)^k\prod_{i=1}^j t(I_i)
\end{equation}
uniformly in $F,z$ and the length sets.
\end{lemma}

\begin{proof}
For $j=0$, require all bonds incident to $F$ to be absent. This costs a factor of at most $e^{\beta M|F|}$ in comparing exterior probabilities to full probabilities. Indeed the absence event is independent of the induced graph and has probability at least $e^{-\beta M|F|}$. By transitivity and \eqref{eq:input},
\[
 \Pp^F(n\le |D|<\infty)\le \min\{1,b e^{\beta M|F|-c\sqrt n}\}.
\]
For $n\ge (2\beta M|F|/c)^2$ the second bound is at most $b e^{-c\sqrt n/2}$. Splitting at that threshold gives the claimed polynomial bound for every moment.

Proceed by induction on $j$, with all $p$ available at each step. Remove the first marked bond copy. At least one endpoint $x$ is still in the component of $z$, by following a simple path from $z$ to the bond. Count every orientation $(x,y)$ with this property. This gives an upper bound, with two orientations possible if the endpoints remain connected.

For a Poisson count $Z$ of mean $\lambda$, summing its mass function gives $\Ee[Z f(Z-1)]=\lambda\Ee f(Z)$ for nonnegative $f$, with the zero term omitted. Applied pair by pair, this lets us sum over the removed copy by starting with the original law, choosing $x$ in the current finite root component $D$ and inserting a bond to $y\notin F$ of length in $I_1$ with weight $\beta J(x,y)$. All summands are nonnegative. Given the vertex set and internal bonds of $D$, the graph outside $F\cup D$ retains its product law, since the cluster event only inspects internal and incident pairs.

If $y\in D$ put $E_y=\varnothing$. Otherwise take $E_y$ to be its cluster outside $F\cup D$. Count only finite $E_y$. After insertion the cluster has size $|D|+|E_y|$, and all remaining marked copies lie in $D$ or $E_y$. For each allocation of the remaining marks expand $(|D|+|E_y|)^p$ by the binomial theorem. By the induction hypothesis the conditional contribution from $E_y$ is bounded by a polynomial in $1+|F|+|D|$ times the product of $t(I_i)$ for its assigned marks. The bound also holds for the empty set, which carries no marks. The sum of insertion weights is at most $\beta |D|t(I_1)$. Applying the induction hypothesis to the resulting powers of $|D|$ and the marks assigned to $D$ proves \eqref{eq:marks}.
\end{proof}

\begin{lemma}\label{lem:far}
For each integer $p\ge0$ there are constants $a,k$ such that
\begin{equation}\label{eq:diam}
 \Ee^F[|D|^p\ind_{\{\diam D>r\}}\,;\,D\text{ finite}]
 \le a(1+|F|)^k U(r).
\end{equation}
If $d(z,F)>r$, the exterior percolation probability satisfies
\begin{equation}\label{eq:influence}
 0\le\theta-\Pp^F(|D|=\infty)\le a(1+|F|)^k U(r)
\end{equation}
with possibly different constants.
\end{lemma}

\begin{proof}
If $|D|=m$ and $\diam D>r$, a simple path contains a bond longer than $r/m$. For an integer $\ell>q+1$, bound the contribution at size $m$ in \eqref{eq:diam} by
\[
 m^{-\ell}\Ee^F[|D|^{p+\ell} N_{(r/m,\infty)}(D)\,;\,D\text{ finite}]
 \le a(1+|F|)^k m^{q-\ell}U(r).
\]
Summing proves \eqref{eq:diam}. For \eqref{eq:influence} restore the vertices of $F$ and their incident bonds. If $D$ was finite and $z$ now percolates, some bond goes from $D$ to $F$. Either $\diam D>r/2$, or every such bond has length greater than $r/2$. The latter possibility costs at most $\beta T(r/2)\Ee^F[|D|\,;\,D\text{ finite}]$ by independence. Use \eqref{eq:diam}, Lemma~\ref{lem:marks} and $U(r/2)\le2^qU(r)$.
\end{proof}

\section{The longest bond and the cutoff loss}

\begin{proof}[Proof of \eqref{eq:long}]
Write $N=N_{(R,\infty)}(C)$ on the event that $C$ is finite. By Lemma~\ref{lem:marks} with two marks,
\[
 0\le \Ee[N\,;\,C\text{ finite}]-\Pp(B_R)
 \le \tfrac12\Ee[N(N-1)\,;\,C\text{ finite}]=O(T(R)^2).
\]
For a finite set $D$ containing $o$ define
\[
 g_D(y)=
 \begin{cases}
  \tfrac12,& y\in D,\\
  \Pp^D(\text{the cluster of }y\text{ is finite}),&y\notin D.
 \end{cases}
\]
The insertion calculation of Lemma~\ref{lem:marks} gives the exact identity
\begin{equation}\label{eq:insert}
 \Ee[N\,;\,C\text{ finite}]
 =\beta\Ee\left[\sum_{x\in C}\sum_{y:\ d(x,y)>R}J(x,y)g_C(y)
 \,;\, C\text{ finite}\right].
\end{equation}
Indeed, if deleting the copy separates the endpoints, exactly one orientation starts in the root component and the other component must be finite. Otherwise both orientations start there and each receives weight $1/2$.

For $\diam C\le R/2$, every $y$ in the sum has $d(y,C)>R/2$. Replacing $g_C(y)$ by $1-\theta$ costs at most $a(1+|C|)^k U(R)$ per unit weight by \eqref{eq:influence}. For $\diam C>R/2$ use the bound one on the difference. The sum of weights is $|C|T(R)$, so Lemmas~\ref{lem:marks} and \ref{lem:far} bound the total error by $O(T(R)U(R))$. The resulting main term is $\beta(1-\theta)\chi_{\fin}T(R)$.
\end{proof}

\newpage
\begin{proof}[Proof of \eqref{eq:loss}]
Let $G_R$ be the event that $C_R$ is finite and at least one omitted bond is incident to it, including bonds internal to $C_R$. We have the disjoint union
\[
 G_R=\{|C_R|<\infty,\ |C|=\infty\}\ \dot\cup\ B_R.
\]
In fact, if no omitted bond touches the finite cutoff cluster, it is already the full cluster with all its bonds. Given a finite $C_R=D$, the omitted bonds retain their original product law, so the conditional probability of $G_R$ is $1-e^{-\beta w_R(D)}$ with
\[
 w_R(D)=|D|T(R)-\sum_{\{x,y\}\subset D:\ d(x,y)>R}J(x,y).
\]
The subtraction counts internal pairs just once. In particular,
\[
 \Ee[X_R\ind_{G_R}]\le\beta T(R)\Ee X_R^2=O(T(R)).
\]
Also $\Ee[X_\infty\ind_{G_R}]=\Ee[X_\infty\ind_{B_R}]=O(T(R))$ by Lemma~\ref{lem:marks}. Off $G_R$ the two sizes agree with the zero convention. Thus $\Ee X_R=\chi_{\fin}+O(T(R))$ and
\[
 \Ee[X_R\ind_{\{\diam C_R>R\}}]
 \le \Ee[X_R\ind_{G_R}]+\Ee[X_\infty\ind_{\{\diam C>R\}}]=O(U(R))
\]
by \eqref{eq:diam}. The subtracted sum in $w_R(D)$ is at most $|D|T(R)\ind_{\{\diam D>R\}}$. Using $0\le u-1+e^{-u}\le u^2/2$ for $u\ge0$ and the second moment in \eqref{eq:input} now gives
\[
 \Pp(G_R)=\beta\chi_{\fin}T(R)+O(T(R)U(R)).
\]
Subtracting \eqref{eq:long} with its proved remainder gives the claimed estimate.
\end{proof}

\section{From longest bond to radius}

\begin{proof}[Proof of \eqref{eq:window}]
Suppose $|C|=m<\infty$. If $\rad C>R$ but $L(C)\le R-h$, take a simple path to a vertex beyond distance $R$. Its longest bond exceeds $R/m$, and the remaining bonds have total length greater than $h$, so another exceeds $h/m$.

Conversely, if $\rad C\le R$ but some bond has length greater than $R+h$, both endpoints must be farther than $h$ from $o$ by the triangle inequality. At least one endpoint can be reached by a simple path avoiding that bond. This gives a second bond longer than $h/m$.

All remaining cases in the symmetric difference require a bond of length in $(R-h,R+h]$, of probability on finite clusters at most $a[T(R-h)-T(R+h)]$ by Lemma~\ref{lem:marks}. For the two distinct bonds just found, take an integer $\ell>2q+1$. Their contribution is bounded by
\begin{align*}
 &\sum_{m\ge1}m^{-\ell}
 \Ee[|C|^\ell N_{(R/m,\infty),(h/m,\infty)}(C)\,;\,C\text{ finite}]\\
 &\hspace{1cm}\le a\sum_{m\ge1}m^{-\ell}T(R/m)T(h/m)
 \le a U(R)U(h)\sum_{m\ge1}m^{2q-\ell}.
\end{align*}
This proves \eqref{eq:window} and completes Theorem~\ref{thm:main}.
\end{proof}

\newpage
\section{A doubling tail with jumps}

\begin{proposition}\label{prop:lacunary}
There is a translation-invariant kernel on $\mathbb Z^2$ with doubling $T$ for which $\Pp(A_R)/T(R)$ has no limit at any fixed finite $\beta>\beta_c$.
\end{proposition}

\begin{proof}
Use the nearest-neighbour host and assign rate one to its edges. Give displacements $\pm 2^j e_1$ rate $2^{-j}$ for $j\ge1$, where $e_1=(1,0)$, and all remaining pairs rate zero. For large $\beta$ the nearest-neighbour subgraph percolates by the Peierls argument. A finite root cluster in that subgraph requires a surrounding closed dual circuit. There are $O(n3^n)$ possible circuits of length $n$ by starting where they cross a fixed ray and counting nonbacktracking walks. The sum of their probabilities tends to zero since each costs $e^{-\beta n}$. On $[2^j,2^{j+1})$ we have $T(R)=2^{1-j}$ for $j\ge1$, so the tail is doubling. Take $q$ large enough that $U=O(T)$.

At $R=3\cdot 2^{j-1}$ the interval $(R-R/4,R+R/4]$ contains no bond lengths of positive rate. By \eqref{eq:window} and \eqref{eq:long}, $\Pp(A_R)/T(R)$ tends to $\beta(1-\theta)\chi_{\fin}$ on this sequence.

At $R=2^j$, every bond longer than $R$ has length at least $2R$. The second case in the proof of \eqref{eq:window}, with $h=R/4$, thus gives $\Pp(B_R\setminus A_R)=O(T(R)^2)$. On the other hand, require the two bonds
\[
 \{o,Re_1\},\qquad \{Re_1,(R+1)e_1\}
\]
to be open and all other pairs incident to these three vertices to be closed. This event lies in $A_R\setminus B_R$ and has probability at least
\[
 (1-e^{-\beta 2^{-j}})(1-e^{-\beta})e^{-3\beta M}\ge c_\beta 2^{-j}
\]
for a constant $c_\beta>0$. Hence the lower limit along powers of two strictly exceeds the limit on the first sequence.
\end{proof}

\end{document}